\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Gödel’s 1931 Provability Predicate Is Incorrect over \unichar{"2115}},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={Gödel numbering, provability, arithmetization of syntax, incompleteness, Lean 4}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\eps}{\varepsilon}

\newcommand{\N}{\mathbb N}

\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\Bew}{\operatorname{Bew}}
\newcommand{\Fml}{\operatorname{Form}}
\newcommand{\Ax}{\operatorname{Ax}}
\newcommand{\Imp}{\operatorname{Imp}}
\newcommand{\Gen}{\operatorname{Gen}}
\newcommand{\Ac}{\operatorname{Acc}}

\newcommand{\Flg}{\operatorname{Flg}}
\newcommand{\g}{G\"odel}
\title[G\"odel's 1931 provability predicate]{G\"odel's 1931 Provability Predicate\\ Is Incorrect over $\mathbb{N}$}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25729450}{10.5281/zenodo.25729450}}
\edef\archivefile{\detokenize{Gödel's 1931 Provability Predicate Is Incorrect over ℕ.zip}}
\IfFileExists{\archivefile}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\archivefile} >>} file {\archivefile}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F <FEFF004700F600640065006C0027007300200031003900330031002000500072006F0076006100620069006C006900740079002000500072006500640069006300610074006500200049007300200049006E0063006F007200720065006300740020006F00760065007200202115002E007A00690070> /UF <FEFF004700F600640065006C0027007300200031003900330031002000500072006F0076006100620069006C006900740079002000500072006500640069006300610074006500200049007300200049006E0063006F007200720065006300740020006F00760065007200202115002E007A00690070> /Desc (Lean sources, verification logs and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [<FEFF004700F600640065006C0027007300200031003900330031002000500072006F0076006100620069006C006900740079002000500072006500640069006300610074006500200049007300200049006E0063006F007200720065006300740020006F00760065007200202115002E007A00690070> \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{A copy of the separate Lean archive is embedded in this PDF.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\newcommand{\Bw}{\operatorname{Bw}}
\newcommand{\Fl}{\operatorname{Fl}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Neg}{\operatorname{Neg}}
\newcommand{\Dis}{\operatorname{Dis}}
\newtheorem*{axlemma}{Axiom lemma}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{tfm:msbm10/N}{2115}
\fi
\begin{document}
\begin{abstract}
\g's 1931 provability predicate is correct on every formula code, yet it also accepts infinitely many odd numbers that his formula predicate rejects. We give a three-line counterexample and characterize all accepted numbers. For $r>0$, move the exponents of its prime divisors to the initial primes in order. Then $\Bew(r)$ holds exactly when the resulting number codes a provable formula. We prove that every number passing the axiom test also passes the formula test, including the substitution and type-raising cases. A missing lower bound in equation~(5) makes the relative proof predicate empty. Restoring it recovers the intended equivalence on formulas. Lean verifies the results.
\end{abstract}
\maketitle
\section{What the proof test asks}
\g\ glosses Definition~46 as \quotedblbase$x$ ist eine \emph{beweisbare Formel}\textquotedblleft\ \cite[p.~186]{G}. He specifies the numerical meaning on p.~179. A relation holds of numbers exactly when they are the assigned codes of related objects. Footnote~26 takes lower-case Latin variables to range over $\N$ including zero unless restricted. This matters even for a correctly encoded proof array. Equation~(7) on p.~187 quantifies over $x$ without a formula restriction.

Write $p_i$ for prime number $i$, starting at $p_1=2$. A string of positive symbol numbers has code $[e_1,\ldots,e_k]=\prod_{i=1}^k p_i^{e_i}$. For $x>0$ write $x=\prod_{i=1}^k q_i^{e_i}$ with distinct primes $q_1<\cdots<q_k$ and $e_i>0$. Put
\[
 L(x)=(e_1,\ldots,e_k),\qquad N(x)=[e_1,\ldots,e_k].
\]
For $0$ and $1$ take the empty list, of code $1$. A number $x$ is \emph{canonical} if $N(x)=x$. Thus $12=2^2\cdot3$ and $45=3^2\cdot5$ give the same list and $N(45)=12$. Our $N$ denotes normalization, distinct from the prefix operation in Definition~16.

We transcribe \cite[pp.~182--187]{G} in modern notation. Write $g_i(w)=i\,Gl\,w$ for the exponent reader and $\ell$ for length. With $*$ as in Section~2, associated to the left, $R(t)=2^t$ and $E(u)=R(11)*u*R(13)$, Definitions~9--10, 13--15 and~32 give, in prefix notation,
\[
\begin{aligned}
 \Neg(u)&=R(5)*E(u),& \Dis(u,v)&=E(u)*R(7)*E(v),\\
 \Imp(u,v)&=\Dis(\Neg(u),v),&\Gen(v,u)&=R(v)*R(9)*E(u).
\end{aligned}
\]
Write $w_i=g_i(w)$ and put $J_i(w)\iff\exists p,q\, (0<p,q<i\ \land\ \Fl(w_i,w_p,w_q))$. Definitions~43--46 then read
\[
\begin{aligned}
 \Fl(x,y,z)&\iff y=\Imp(z,x)\ \lor\ \exists v\le x\,(\Var(v)\land x=\Gen(v,y)),\\
 \Bw(w)&\iff \ell(w)>0\ \land\ \forall i\,\bigl(0<i\le\ell(w)\to \Ax(w_i)\lor J_i(w)\bigr),\\
 w\,B\,x&\iff \Bw(w)\land w_{\ell(w)}=x,\qquad
 \Bew(x)\iff \exists w\, (w\,B\,x).
\end{aligned}
\]
The first alternative in $\Fl$ builds an implication using the proposed conclusion. The final comparison in $B$ retains the proposed number itself. The implication depends only on the list $L(x)$, while the last entry of the array may use any primes.

\section{Three lines and an odd conclusion}
Let $P=X_2(0)$ have list $(17^2,11,1,13)$, using a capital letter for \g's $x_2$. Write $a,d,c$ for the respective codes of
\[
 A=(P\vee P)\to P,\qquad D=A\vee A,\qquad C=A\to D .
\]
\begin{theorem}\label{main}
For every $r>0$ with $N(r)=d$, the number $w=2^a3^c5^r$ satisfies $w\,B\,r$ in Definition~45. In particular, writing $d=\prod_{i=1}^{55}p_i^{e_i}$, put
\[
 r_s=\prod_{i=1}^{55}p_{i+s+1}^{e_i}\qquad(s\ge0).
\]
Then $r_s>s$, $r_s$ is odd, $\Bew(r_s)$ holds and $\Fml(r_s)$ fails. Thus infinitely many numbers pass Definition~46 and fail Definition~23.
\end{theorem}

\begin{proof}
The crucial identity, proved in Proposition~\ref{concat}, is
\begin{equation}\label{imp}
 \Imp(u,v)=\Imp(N(u),N(v))=\Imp(u,N(v)).
\end{equation}
Definition~43 tests modus ponens with conclusion $x$ and premises $y,z$ by asking whether $y=\Imp(z,x)$. Here is the complete proof array.
\[
\begin{array}{ccl}
 \text{Line}&\text{Entry}&\text{Reason}\\ \hline
 1 & a & \text{II.1 with }P\\
 2 & c & \text{II.2 with }A\text{ in both places}\\
 3 & r & c=\Imp(a,d)=\Imp(a,r)\quad\text{by \eqref{imp}.}
\end{array}
\]
The schemes on p.~178 give the first two entries by Definitions~35--36. Indeed $P$ is elementary, and $P,P\vee P,\neg(P\vee P),A$ is a formation sequence. Proposition~\ref{formation} verifies the formation bound. Each substituted formula code is at most the enclosing axiom code, since bracketing and concatenation can only move its exponents to larger primes.

The three exponents of $w$ are positive, and the indices for line~3 are $2,1$ in that order. Definition~44 therefore accepts $w$. Definition~45 compares the last exponent with $r$ itself, so the conclusion survives unchanged. For $r_s$ the first prime divisor is $p_{s+2}>s$, and $N(r_s)=d$. Every formula has a nonempty canonical code by Proposition~\ref{formation}, hence is even.
\end{proof}

As a numerical check, $r_0$ has $4{,}276$ decimal digits. Its first and last fifteen digits are $167092610637809$ and $386886376953125$. The proof number needs no decimal expansion. Its three prime powers specify it exactly.

\smallskip
\noindent\textit{The exponent reader.} Put $p_0=0$. Let $\eps_{j\le b}$ select the least nonnegative witness up to $b$, returning zero on failure. With $s_i(x)$ denoting $i\,\mathrm{Pr}\,x$, Definitions~3 and~6--8 are
\[
\begin{aligned}
 s_0(x)&=0,\qquad s_{i+1}(x)=\eps_{q\le x}\,[q\text{ prime}\land q\mid x\land q>s_i(x)],\\
 g_i(x)&=\eps_{j\le x}\,[s_i(x)^j\mid x\land s_i(x)^{j+1}\nmid x],\\
 \ell(x)&=\eps_{i\le x}\,[s_i(x)>0\land s_{i+1}(x)=0],\\
 x*y&=\eps_{z\le p_{\ell(x)+\ell(y)}^{\,x+y}}\bigl[
  (\forall i\le\ell(x)\quad g_i(z)=g_i(x))\\
 &\hspace{40mm}\land(\forall\,0<i\le\ell(y)\quad g_{\ell(x)+i}(z)=g_i(y))\bigr].
\end{aligned}
\]
For $x>1$ the scan visits the $k$ prime divisors in order, then returns zero. As $k\le x$, $\ell(x)=k$. For $0$ and $1$ the length is zero. The reader gives each occupied exponent exactly, and returns zero at index zero and at the first missing position. Later the scan can restart.

\begin{proposition}\label{concat}
If $m=\ell(x)+\ell(y)>0$, the minimum $x*y$ in Definition~8 is the code on the first $m$ primes of the concatenation of $L(x)$ and $L(y)$. In particular \eqref{imp} holds for all $u,v$, and $\Gen(v,N(u))=\Gen(v,u)$.
\end{proposition}

\begin{proof}
All $m$ prescribed entries are positive. A shorter candidate fails at its first missing entry. In any remaining candidate the $i$th prime divisor is at least $p_i$, and any extra factors only increase the product. The proposed code matches every prescribed entry, including the equality at index zero on the left.

It also meets the bound $p_m^{x+y}$. The sum of the exponents of a positive integer is less than the integer itself. For the empty product this is $0<1$. Adjoining a factor $q^e$ to a product $b$ with exponent sum $t<b$ gives $e+t<(e+1)b\le q^e b$. At input zero the empty sum suffices. Thus the combined exponent sum is at most $x+y$. Bracketing inserts the symbols $11,13$, so all concatenations needed for implication and generalization have positive total length. Reading the same list twice gives $N(N(x))=N(x)$, which proves the identities.
\end{proof}

\section{Why the axiom test produces formulas}

A type-one sign is zero or a type-one variable, in either case preceded by any number of successor symbols. A variable of type $n\ge1$ has number $p^n$ for a prime $p>13$. For $n>1$ the only signs are variables of that type. An elementary formula applies a variable of type $n+1$ to a sign of type $n$. These are Definitions~11--12 and~18--20. A formation array starts from elementary formulas and uses negation, disjunction or generalization with a variable, retaining the bound of Definition~21.

\begin{proposition}\label{formation}
Definition~23 recognizes precisely the formulas built from Definition~20 by the operations of Definition~21. Each has a nonempty canonical code. If $z$ and $\Imp(z,x)$ are formulas and $N(x)=x$, then $x$ is a formula.
\end{proposition}

\begin{proof}
Induction along a formation array gives a construction tree. Each elementary formula and each constructor produces a nonempty canonical code by Proposition~\ref{concat}. The last comparison in Definition~23 is exact. Conversely, list the nodes of a construction tree after their children, using both copies of any repeated subtree. In Definition~22 the two earlier indices may coincide, since unary rules ignore the second argument. Each node contributes at least one symbol. For a root code $b$ of length $k$, the list thus has at most $k$ entries, each at most $b$ by monotonicity of the primes. Its code is at most $p_{k^2}^{bk^2}$, as required.

For the last assertion, an implication begins with $11$, which excludes an atom, negation and generalization. It must be a disjunction. Every formula has balanced brackets with nonnegative prefix depth, by induction on its construction. Thus $E(u)$ for a formula $u$ first returns to depth zero at its final bracket. Since $\Neg(z)$ is a formula, applying this to $E(\Neg(z))$ fixes the separator and the right block $E(x)$. Stripping its outer brackets gives the list $L(x)$ of a formula. Its canonical code is $N(x)=x$.
\end{proof}

\begin{axlemma}
For every $x$, $\Ax(x)$ in Definition~42 implies $\Fml(x)$ in Definition~23.
\end{axlemma}
\begin{proof}
We use $17^i,19^i$ for the fixed variables $x_i,y_i$ and expand equality as on p.~177, note~21. The three axioms of group~I are formulas by their displayed types. The four propositional schemes and III.2 combine formula inputs by constructors. In IV the types of $u,v$ are $n+1,n$, so $u(v)$ is elementary and the remaining operations preserve formulas. The numerical bounds for the arguments of an application and for the variable in a generalization follow from $v\le 2^v$ and monotonicity of the primes. It remains to justify III.1 and V.

\smallskip\noindent\textit{Substitution (Definitions 24--31, 38).}
Let $v$ be a variable of type $n$, $z$ a sign of that type and $b$ a formula. The one-symbol step below uses only that $b$ is a nonempty canonical code, so it applies at every stage. First consider replacing the symbol at position $i=|U|+1$ in $L(b)=U\,v\,V$. The codes of $U,V$, including an empty segment, are at most $b$. They witness the split in Definition~27. Every witness gives the same two lists, since their concatenation with the specified symbol is prescribed and the cut position is fixed. The proposed code of $U\,L(z)\,V$ is at most $p_{\ell(b)+\ell(z)}^{b+z}$ by the exponent-sum argument of Proposition~\ref{concat}. The minimum therefore returns exactly that canonical code.

\newpage
If the count in Definition~29 is zero there is nothing to replace. Otherwise, before the first zero of the position search $\mathrm{St}$, every selected index passes the free-occurrence test. The indices strictly decrease by Definition~28. Each step returns a nonempty canonical code and leaves the prefix through the next selected position unchanged. The final list is obtained by simultaneous replacement at the selected original positions, even when some replacements lengthen the string. We need only that the selected positions are free.

No selected occurrence can be the variable introducing a quantifier. Indeed, for a subformula $\Gen(v,u)$ the surrounding prefix and suffix, together with $u$, witness Definition~24 at its first symbol. All three codes are bounded by the root code. Now induct on the original construction tree. At an elementary formula, replacing a variable preserves its type by uniqueness of the prime-power exponent. In type one any preceding successors remain valid. Higher-type signs are single variables. Connectives and brackets are unchanged, and the binder observation handles generalization. Thus the result of $\mathrm{Sb}$ is a formula. The additional restriction on capture in Definition~37 is unnecessary for this syntactic conclusion.

\smallskip\noindent\textit{Type raising (Definitions 33, 41).}
In the extensionality axiom $z_4$, expanding $x_2=y_2$ introduces a bound variable $x_3$ of type three (p.~177, note~21). Raising by $n$ fixes symbols $e\le13$ and replaces each variable $e=p^k$ by $e\,s_1(e)^n=p^{k+n}$. This includes $x_3$, so all applications still have adjacent types and the resulting string is a formula. Put $b=z_4$. Each new exponent is at most $e b^n$, since for variables $p\le e\le b$. Multiplication gives the bound $b^{b^n}$ of Definition~33. The raised code matches all required entries, including zero at position zero. It is least by the same first-missing-entry argument as in Proposition~\ref{concat}, even though no length equality is imposed. Thus the bounded minimum returns precisely the raised formula.
\end{proof}

\section{Exactly which numbers pass?}

For a numerical axiom predicate $S$, write $\Ac_S$ for Definitions~43--46 with $S$ in place of $\Ax$. Let $D_S$ be the least set containing $S$ and closed under generalization and the rule
\[
  t,\ \Imp(t,x)\ \Longrightarrow\ x \qquad \text{provided }N(x)=x .
\]
Generalization throughout retains the variable test and bound $v\le\Gen(v,y)$ in Definition~43. Let $T_S$ be the least set of formula codes containing the formula members of $S$ and closed under the two rules on formulas.
Here and in the abstract, provability means membership in this syntactic closure for the numerical axioms and rules of \cite{G}. The argument does not require an independent semantic interpretation of substitution.

\begin{theorem}\label{class}
Suppose every member of $S$ is canonical and has positive length. Then $0\notin D_S$ and $\Ac_S(0)$ fails. For $r>0$,
\begin{equation}\label{exact}
 \Ac_S(r)\ \Longleftrightarrow\
 r\in D_S\ \ \text{or}\ \ 
 \exists t\in D_S\ \bigl(\Imp(t,N(r))\in D_S\bigr).
\end{equation}
\end{theorem}
\begin{proof}
The defining rules preserve canonicity, so every member of $D_S$ is fixed by $N$, whereas $N(0)=1$. A nonempty array always ends in a positive exponent.

Normalize every entry of an accepted array. Axioms remain unchanged. Generalization commutes with normalization, and \eqref{imp} turns each modus ponens step into one with canonical conclusion. Induction puts each normalized entry in $D_S$. If the last step is an axiom or a generalization, its original output is already canonical. Otherwise its two normalized premises give the second alternative in \eqref{exact}.

Conversely every derivation in $D_S$ yields an accepted array. Start with one entry for an axiom. For an inference, concatenate the premise arrays, shifting the references in the second by the length of the first, then append the conclusion. For generalization the Lean construction duplicates the premise array for uniformity, although Definition~44 permits $p=q$. In the second alternative of \eqref{exact} append $r$ by \eqref{imp}. Positivity makes it a legitimate exponent.
\end{proof}

\newpage
\begin{theorem}\label{full}
If $S$ consists of formulas and contains $X\to(X\vee X)$ and $(X\vee X)\to X$ for every formula $X$, then for all $r\in\N$,
\[
                 \Ac_S(r)\ \Longleftrightarrow\ N(r)\in T_S .
\]
In particular, for \g's arithmetic predicates,
\[
 \boxed{\Bew(r)\ \Longleftrightarrow\ N(r)\in T_{\Ax}.}
\]
Thus $\Bew$ is correct on every formula code. Every provable formula has infinitely many odd preimages under $N$ accepted by $\Bew$.
\end{theorem}
\begin{proof}
By Proposition~\ref{formation}, induction on derivations gives $D_S=T_S$. The case $r=0$ follows since $1$ encodes the empty list. Otherwise normalization gives the forward direction. Conversely, from a proof of $X=N(r)$ append
\[
 X\to(X\vee X),\quad X\vee X,\quad (X\vee X)\to X,\quad r .
\]
The last inference uses \eqref{imp}. The axiom lemma and schemes II.1 and II.2 now give the specialization. Every formula code is fixed by $N$. Shifting the primes of any such proved code as in Theorem~\ref{main} gives the unbounded family.
\end{proof}

\section{The zero index and the two repairs}
On p.~187 let $\kappa$ be any class of formulas. Write $\Flg(\kappa)=T_{\Ax\cup\kappa}$ for the least formula closure containing the axioms and $\kappa$. In the notation of Section~1, (5), (6) and (6.1) give
\[
\begin{aligned}
 \Bw_\kappa(w)&\iff \ell(w)>0\land
  \forall i\,\bigl(i\le\ell(w)\to\Ax(w_i)\lor w_i\in\kappa\lor J_i(w)\bigr),\\
 \Bew_\kappa(x)&\iff\exists w\,(\Bw_\kappa(w)\land w_{\ell(w)}=x).
\end{aligned}
\]
Write $\Bew_\kappa^+$ for the result of restoring $0<i\le\ell(w)$ as in Definition~44.

\begin{theorem}\label{zero}
The printed $\Bew_\kappa$ is empty. Both assertions on p.~187 fail,
\[
 \forall x\,(\Bew_\kappa(x)\leftrightarrow x\in\Flg(\kappa))\quad\text{\rm(7)},\qquad
 \forall x\,(\Bew(x)\to\Bew_\kappa(x))\quad\text{\rm(8)}.
\]
With the index restored, (8) holds and
\[
 \Bew_\kappa^+(r)\ \Longleftrightarrow\ N(r)\in\Flg(\kappa)\qquad(r\in\N).
\]
Thus (7) holds on every formula code but fails on the unrestricted domain.
\end{theorem}
\begin{proof}
At $i=0$ we have $w_0=0$. Zero is neither an axiom nor a formula and $0<p,q<0$ is impossible. Yet $a\in\Flg(\kappa)$ and $2^a$ proves $a$. Restoring the lower bound admits every original proof. Apply Theorem~\ref{full} to $\Ax\cup\kappa$. For a formula $r$, $N(r)=r$, while $r_0$ passes the corrected test and cannot belong to a class of formulas.
\end{proof}

\begin{proposition}\label{repair}
With positive indices, a final formula check suffices to recover the two formula closures.
\[
 \Bew(r)\land\Fml(r)\ \Longleftrightarrow\ r\in T_{\Ax},\qquad
 \Bew_\kappa^+(r)\land\Fml(r)\ \Longleftrightarrow\ r\in\Flg(\kappa).
\]
For any seed predicate $S$, checking $\Fml$ on every line, including seeds, gives exactly $T_S$ as the set of possible conclusions, with or without a canonical outer array.
\end{proposition}
\begin{proof}
The first claims follow from Theorems~\ref{full} and~\ref{zero}. For the last, induct on the checked lines in one direction. In the other, encode the derivation on the initial primes as in Theorem~\ref{class}, retaining every formula check.
\end{proof}

Theorem~\ref{full} justifies restricting inputs to formulas. Under the numerical convention of p.~179, however, the extra numbers matter. Requiring a canonical proof number leaves every witness in Theorem~\ref{main} intact. Neither defect refutes an incompleteness theorem.

\newpage
\section{Textual evidence and verification}

Heck \cite{H} observed multiplicity before imposing the bound in Definition~8 and credited Urquhart with a proof of the bound. Here multiplicity persists at fixed length. The implication is canonical, but Definition~45 retains the original exponent.

The table uses $i$ for the line tested and $p,q$ for its premises. The two drafts, as transcribed by von Plato, already omit the lower bound on $i$. They allow the current line as a premise, so Theorem~\ref{zero} concerns the journal text specifically.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Source & Line tested & Premises\\\midrule
Shorthand, leaf 263L \cite[p.~150]{V} & $i\le\ell(w)$ & $p,q\le i$\\
Typescript, p.~28 \cite[p.~190]{V} & $i\le\ell(w)$ & $p,q\le i$\\
Journal, Definition~44 \cite[p.~186]{G} & $0<i\le\ell(w)$ & $0<p,q<i$\\
Journal, equation~(5) \cite[p.~187]{G} & $i\le\ell(w)$ & $0<p,q<i$\\
Hirzel, equation~(5) \cite[p.~15]{M} & $i\le\ell(w)$ & $0<p,q<i$\\
\bottomrule
\end{tabular}
\end{center}
Shankar \cite{S} and Paulson \cite{P} formalized incompleteness for object theories based on hereditarily finite sets. O'Connor \cite{O} used Cantor pairing for syntax. Here we verify the original prime-divisor scan, bounded minima and final numerical comparison.

\smallskip\noindent\textbf{Formal verification.}
\leanarchive\ The \href{https://doi.org/10.5281/zenodo.25729450}{Zenodo deposit} includes the pinned Lean 4.37.1 project and verification logs. Names below belong to the \code{Godel} namespace.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\\midrule
1--3 & \code{output}, \code{digits}, \code{join\_eq}, \code{form\_iff\_tree}, \code{parse\_mp}\\
Axiom lemma & \code{substitution}, \code{raised\_z4}, \code{ax\_form}\\
4--5 & \code{characterization}, \code{natural\_law}, \code{bew\_exact}, \code{bew\_correct}\\
6--7 & \code{failures}, \code{plus\_exact}, \code{plus\_correct}, \code{last\_only\_plus}, \code{repaired}\\
\bottomrule
\end{tabular}
\end{center}
The 554 theorem checks found no axioms beyond \code{propext}, \code{Classical.choice} and \code{Quot.sound}. Lean does not check transcription or historical interpretation.

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}


\begin{thebibliography}{7}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}\setlength{\parsep}{0pt}
\bibitem{G} K. G\"odel. \href{https://doi.org/10.1007/BF01700692}{\"Uber formal unentscheidbare S\"atze der Principia Mathematica und verwandter Systeme I}. \emph{Monatsh. Math. Phys.} \textbf{38} (1931), 173--198.
\bibitem{H} Richard Kimberly Heck. A Bound in G\"odel 1931. 5 March 2017. Accessed 28 December 2026.\newline \url{https://rikiheck.blogspot.com/2017/03/a-bound-in-godel-1931.html}.
\bibitem{V} J. von Plato. \href{https://doi.org/10.1007/978-3-030-50876-0}{\emph{Can Mathematics Be Proved Consistent? G\"odel's Shorthand Notes \& Lectures on Incompleteness}}. Springer, 2020.
\bibitem{M} K. G\"odel. On formally undecidable propositions of \emph{Principia Mathematica} and related systems~I. Translated by M. Hirzel, 27 November 2000, \S\S1--2. Accessed 28 December 2026.\newline \url{https://hirzels.com/martin/papers/canon00-goedel.pdf}
\bibitem{S} N. Shankar. \href{https://www.csl.sri.com/~shankar/goedel-book.html}{\emph{Metamathematics, Machines and G\"odel's Proof}}. Cambridge University Press, 1994.
\bibitem{O} R. O'Connor. \href{https://r6.ca/Goedel/goedel1.html}{Essential incompleteness of arithmetic verified by Coq}. In \emph{TPHOLs 2005}, LNCS 3603, 245--260.
\bibitem{P} L. C. Paulson. \href{https://arxiv.org/abs/2104.13792}{A mechanised proof of G\"odel's incompleteness theorems using nominal Isabelle}. \emph{J. Autom. Reason.} \textbf{55} (2015), 1--37.
\end{thebibliography}
\end{document}